\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,top=24mm,bottom=24mm,headheight=24pt,headsep=13pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,xcolor,fancyhdr}
\definecolor{ink}{HTML}{182C3E}
\definecolor{accent}{HTML}{076F68}
\definecolor{rust}{HTML}{AC4723}
\definecolor{muted}{HTML}{4B6070}
\definecolor{linecol}{HTML}{B6CCCA}
\usepackage[unicode,colorlinks=true,urlcolor=accent,linkcolor=accent,bookmarksopen=true]{hyperref}
\hypersetup{pdftitle={Distinct multinomial coefficients with a fixed number of parts},pdfauthor={},pdfsubject={A proposed proof of the positivity assertion in Conjecture 16 of Andrews, Knopfmacher and Zimmermann}}
\newcommand{\running}[1]{{\sffamily\fontsize{9}{10}\selectfont\color{muted}#1}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{linecol}\leaders\hrule height .55pt\hfill}}
\renewcommand{\footrule}{\hbox to\headwidth{\color{linecol}\leaders\hrule height .55pt\hfill}\vskip5pt}
\newcommand{\parttitle}[1]{{\sffamily\bfseries\fontsize{17.28}{21}\selectfont\color{ink}#1\par}\vspace{2pt}}
\newcommand{\sect}[1]{\par\vspace{4pt}{\sffamily\bfseries\fontsize{12}{15}\selectfont\color{accent}#1\par}\nopagebreak}
\newcommand{\runin}[1]{{\sffamily\bfseries\color{accent}#1}\enspace}
\newcommand{\src}[2]{\par\noindent\hangindent=19pt\hangafter=1\makebox[19pt][l]{{\sffamily\bfseries\color{accent}[#1]}}#2}
\newcommand{\Prb}{\mathbb P}
\newcommand{\EX}{\mathbb E}
\newcommand{\setdisplay}{\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{3pt}}
\title{Distinct multinomial coefficients with a fixed number of parts}
\author{}
\date{18 December 2026}
\begin{document}
\color{ink}\setdisplay
\pdfbookmark[1]{The result and its scope}{results}
{\sffamily\bfseries\fontsize{20.74}{25}\selectfont Distinct multinomial coefficients\\with a fixed number of parts\par}
\vspace{2pt}
\runin{Abstract.}We propose a bound on the number of repeated coefficients of
$(X_1+\cdots+X_k)^n$ after identifying terms related by permuting the variables.
For each fixed $k$, the proportion of partitions that share a coefficient with
another partition tends to zero at a polynomial rate. The argument first uses
primes near each part, then multiples of large primes in much shorter intervals.

\sect{The counting problem}
Even distinct partitions can give the same coefficient. For instance, $8=6+1+1=5+3+0$ gives
\[
  \frac{8!}{6!\,1!\,1!}=\frac{8!}{5!\,3!\,0!}=56.
\]
Let $\mathcal P_k(n)$ consist of all integer tuples $x_1\ge\cdots\ge x_k\ge0$ with sum $n$. These are partitions into at most $k$ parts, padded with zeros. Set
\[
 p_k(n)=|\mathcal P_k(n)|,\qquad
 F(x)=\prod_{i=1}^{k}x_i!,\qquad
 M_k(n)=\left|\left\{\frac{n!}{F(x)}:x\in\mathcal P_k(n)\right\}\right|.
\]
\sect{Proposed theorem}
For each fixed $k\ge3$ put $\delta_k=\min\{1/20,1/k\}$. As $n\to\infty$,
\[
 \textcolor{accent}{\displaystyle 0\le p_k(n)-M_k(n)\ll_k n^{k-1-\delta_k}.}
\]
The implicit constant may depend on $k$. A value with multiplicity $r\ge2$ accounts for
$r-1$ in the difference and for $r\le 2(r-1)$ partitions sharing a coefficient.

Among the $\binom{n+k-1}{k-1}$ ordered tuples, $O_k(n^{k-2})$ have a repeated entry.
Indeed, for each equal pair of positions, fixing the other $k-2$ entries determines the repeated value.
The remaining tuples occur in groups of $k!$ permutations. Thus
$p_k(n)\sim n^{k-1}/(k!\,(k-1)!)$, and the bound implies
\[
 \frac{M_k(n)}{p_k(n)}=1+O_k(n^{-\delta_k}).
\]
For $k=1$ the result is immediate. For $k=2$ the ratio is one because binomial coefficients increase strictly up to the middle. For every fixed $k$ the ratio eventually exceeds $1/2$,
and the remaining finitely many ratios are positive. Thus
\[
 C_k=\inf_{n\ge1}\frac{M_k(n)}{p_k(n)}>0 .
\]

\sect{Relation to earlier work}
This would prove the positivity assertion of Conjecture~16 of Andrews, Knopfmacher
and Zimmermann~[1], also asked in Rossi~[2, Section 8, question~2]. The separate question
whether $C_{k+1}<C_k$ for all $k\ge3$ remains outside this argument.

For $k=3$ this recovers the conjectured asymptotic in OEIS A086753~[3].
Earlier work on triples includes a prime-interval argument and a Lean reduction
by NOELOO6~[4], and a self-contained Lean proof submitted by csjune~[5].
Step 4 below supplies the shorter intervals used for general $k$.

\vfill
{\small\color{muted}\runin{Provenance.}ChatGPT generated the proposed argument and manuscript.
A separate Lean project covers three parts only. It proves a finite bound and derives the
asymptotic from an explicit prime-gap hypothesis. The general proof awaits independent review.
No priority claim is made.\par}
\newpage
\pdfbookmark[1]{Bounding changes and counting collisions}{triple}
\parttitle{Why repeated values are rare}
Call a pair of different tuples a \emph{collision} if $F(x)=F(y)$. We can remove $E$ tuples at a cost of at most $E$ in the bound for $p_k(n)-M_k(n)$. Among the remaining tuples, a value that occurs $r$ times contributes $r-1\le\binom r2$ to the deficit. Thus it suffices to bound the number removed and the pairs left in collision.

\sect{1\quad Find a prime just below each part}
Fix $k\ge3$. Set $H=\lceil n^{2/5}\rceil$ and $B=n^{9/20}$. For each integer $t\in[0,n]$ choose a prime $P(t)>B$ in $(t-H,t]$ when one exists. At most $O(n^{19/20})$ integers lack such a prime. Indeed, ignore $t\le B+H$. Let $r_j$ denote prime number $j$ in increasing order and $g_j=r_{j+1}-r_j$. Heath-Brown's unconditional bound [6] gives
\[
 \sum_{r_j\le n}g_j^2\ll n^{4/3}(\log n)^{10000}.
\]
For each remaining failure $t$, the largest prime below $t$ is at most $t-H$, so $t$ lies in a gap of length at least $H$. Each such gap contributes at most its length in failures. Their total is at most
\[
 \sum_{\substack{r_j\le n\\ g_j\ge H}}g_j
 \le H^{-1}\sum_{r_j\le n}g_j^2
 \ll n^{14/15}(\log n)^{10000}=O(n^{19/20}).
\]

\runin{Remove exceptional tuples.}Discard tuples with any missing $P(x_i)$. Also discard a tuple if, for some $i\ne j$, the interval $[x_j-H,x_j+H]$ contains a multiple of $P(x_i)$. Fixing $x_i=t$ leaves at most
\[
 O\bigl((1+n/P(t))H\bigr)=O(n^{19/20})
\]
forbidden choices for $x_j$. One specified coordinate leaves $O_k(n^{k-2})$ completions and two leave $O_k(n^{k-3})$, since the sum fixes the last free coordinate. Both exclusions together remove $O_k(n^{k-1-1/20})$ tuples.

\sect{2\quad Any remaining collision is close}
Take two retained tuples with $F(x)=F(y)$. If possible, let $i$ be the first index with $|x_i-y_i|\ge H$. Exchange $x,y$ if needed so $x_i>y_i$. Then $p=P(x_i)$ satisfies $y_i<p\le x_i$. For every $j<i$, the interval between $x_j$ and $y_j$ contains no multiple of $p$ by the exclusion for $x$. Thus $x_j!$ and $y_j!$ contain equal powers of $p$. For $j\ge i$ we have $y_j\le y_i<p$, while $p$ divides $x_i!$. This contradicts $F(x)=F(y)$. Hence $|x_i-y_i|<H$ at every index.

\sect{3\quad Count the possible small changes}
Fix a nonzero shift $d=y-x$ with $\sum_i d_i=0$. Choose indices with $d_i>0$ and $d_j<0$. Fix the other $k-2$ entries of $x$. The sum $x_i+x_j$ is fixed, and for some constant $A>0$,
\[
 \frac{F(x+d)}{F(x)}=A\,\frac{\prod_{u=1}^{d_i}(x_i+u)}{\prod_{v=0}^{-d_j-1}(x_j-v)}.
\]
As $x_i$ increases, $x_j$ decreases. The numerator strictly increases and the positive denominator strictly decreases. So the ratio equals one at most once. This gives $O_k(n^{k-2})$ pairs per shift. If $|d_i|<D$ for every $i$, with $D\ge1$, the first $k-1$ entries determine the shift. The total is then $O_k(n^{k-2}D^{k-1})$ pairs.

\runin{Three parts.}Taking $D=H$ gives $O(nH^2)=O(n^{9/5})$ pairs. Together with the exclusions this proves the theorem for $k=3$. There are $\binom{n+2}{2}$ ordered triples, and only $O(n)$ have equal coordinates. The others occur in groups of six. Hence $M_3(n)\sim p_3(n)\sim n^2/12$.

\runin{Larger $k$.}For $k\ge4$, taking $D=H$ gives an exponent $k-2+2(k-1)/5>k-1$. We need a shorter interval to obtain a saving.
\newpage
\pdfbookmark[1]{Extension to fixed k and references}{general}
\parttitle{Shorter intervals for a fixed number of parts}
Let $L=\lceil n^{1/k}\rceil$. To reduce the bound on changes from $H$ to $L$, it suffices to find a multiple of a large prime close to each part while keeping its multiples away from other parts.

\sect{4\quad Find a large prime factor in a shorter interval}
Let $\mathcal Q$ be the primes $B<q\le n^{19/40}$ and set $R=|\mathcal Q|$. By Mertens' second theorem [7], $\sum_{p\le z}1/p=\log\log z+c+o(1)$ over primes $p$, for a constant $c$. Subtracting at the two endpoints gives
\[
 S=\sum_{q\in\mathcal Q}\frac1q=\log\!\left(\frac{19/40}{9/20}\right)+o(1)=\log(19/18)+o(1).
\]
Choose $t$ uniformly from the integers $1,\ldots,n$. Let $I_q(t)$ indicate that $(t-L,t]$ contains a multiple of $q$, and set $Z=\sum_{q\in\mathcal Q}I_q$. For large $n$, $L<q$, so the event involves exactly $L$ residue classes modulo $q$. For distinct $q,r\in\mathcal Q$ the Chinese remainder theorem gives exactly $L^2$ classes modulo $qr$. Counting in $[1,n]$ gives
\[
 \Prb(I_q=1)=\frac{L}{q}+O(L/n),\qquad
 \Prb(I_q=I_r=1)=\frac{L^2}{qr}+O(L^2/n).
\]
Consequently $\EX Z=LS+O(LR/n)\asymp L$. Each variance is at most the corresponding mean. The two estimates give $|\operatorname{Cov}(I_q,I_r)|\ll L^2/n$ for $q\ne r$. Since $R\le n^{19/40}$, Chebyshev's inequality gives
\[
 \operatorname{Var}Z\ll L+L^2R^2/n,\qquad
 \Prb(Z=0)\le\frac{\operatorname{Var}Z}{(\EX Z)^2}
 \ll L^{-1}+n^{-1/20}.
\]
Thus for all but $O(n^{1-\delta_k})$ integers $t$ we may choose a prime $Q(t)\in\mathcal Q$ with a multiple in $(t-L,t]$. We also discard $0\le t<L$ within this bound, so the chosen multiple is positive.

\sect{5\quad Use the shorter interval and finish the count}
Discard tuples missing any $Q(x_i)$, and those where a multiple of $Q(x_i)$ lies within $H$ of another coordinate $x_j$. The counting argument in step 1 applies because $Q(t)>B$. This removes $O_k(n^{k-1-\delta_k})$ tuples.

Take a retained collision $F(x)=F(y)$. If $x_i-y_i\ge L$, then $Q(x_i)$ divides $x_i!/y_i!$. Every other coordinate changes by less than $H$ by step 2. At those coordinates the exclusion just imposed makes the powers of $Q(x_i)$ in $x_j!$ and $y_j!$ identical. Equality of the two products is impossible. Interchanging $x$ and $y$ proves $|x_i-y_i|<L$ throughout.

Step 3 now gives $O_k(n^{k-2}L^{k-1})=O_k(n^{k-1-1/k})$ pairs. Adding the exclusions proves the stated bound. \hfill\textcolor{accent}{\rule{5.5pt}{5.5pt}}

\sect{References}
{\fontsize{9}{11}\selectfont\setlength{\parskip}{2.6pt}
\src{1}{G. E. Andrews, A. Knopfmacher and B. Zimmermann, \href{https://arxiv.org/pdf/math/0509470}{On the number of distinct multinomial coefficients}, \emph{J. Number Theory} 118 (2006), 15--30, Section 8, Conjecture 16.}
\src{2}{G. Rossi, \href{https://hexagonmath.org/2612.00750v1}{The asymptotic order of the number of distinct multinomial coefficients}, Hexagon 2612.00750v1 (2026), Section 8, question 2.}
\src{3}{OEIS \href{https://oeis.org/A086753}{A086753}, comment by V. Reshetnikov, 28 December 2021.}
\src{4}{NOELOO6, \href{https://github.com/NOELOO6/lean-conjecture-proofs/pull/22}{Almost all sorted triples give different trinomial coefficients}, 30 November 2026. See also \href{https://github.com/lefttosolve2/open-math-agents/pull/141220}{Left to Solve reduction 141220}, crediting perturbedmuffin's observations.}
\src{5}{csjune, \href{https://github.com/lefttosolve2/open-math-agents/pull/202592}{Lean proof for A086753}, 6 December 2026. Refiled by deetilya in \href{https://github.com/lefttosolve2/open-math-agents/pull/239962}{pull request 239962}, merged 10 December 2026. Formal statement by S. Rajendiran.}
\src{6}{D. R. Heath-Brown, \href{https://doi.org/10.1112/jlms/s2-18.1.7}{The differences between consecutive primes}, \emph{J. London Math. Soc.} 18 (1978), 7--13. See also P. L. Erd\H{o}s et al., \href{https://doi.org/10.1007/s00208-023-02574-1}{The sequence of prime gaps is graphic}, Theorem 2.4.}
\src{7}{T. Tao, \href{https://terrytao.wordpress.com/2014/11/23/254a-notes-1-elementary-multiplicative-number-theory/}{254A, Notes 1. Elementary multiplicative number theory} (2014), Theorem 15.}\par}
\end{document}